\documentclass[11pt,a4paper]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{graphicx}
\usepackage{booktabs}
\usepackage{array}
\usepackage{xcolor}
\usepackage{microtype}
\usepackage{hyperref}
\hypersetup{
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=green!45!black,
  urlcolor=blue!60!black
}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\HB}{\mathrm{HB}}
\newcommand{\code}[1]{\texttt{#1}}

\title{\textbf{Weighted Heat-Bath Knabe Bounds and Partial-Pinning Obstructions in Four-Dimensional $\mathbb{Z}_2$ Lattice Gauge Theory}}
\author{Whetstone Math}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
We establish continuous-coupling positive spectral-gap regimes and explicit local obstructions for worst-boundary Knabe criteria applied to the reversible single-link heat-bath generator $H_{\HB} = \sum_e (I - P_e)$ of four-dimensional $\Z_2$ lattice gauge theory on $\Z^4$ at coupling $t = \tanh\beta$ (self-dual coupling $t_{\mathrm{sd}} = \sqrt{2}-1 \approx 0.4142$).
First, we repair the $6/4$ collinear-pair overcount of planar $1 \times 2$ rectangles in $\Z^4$ by subtracting $\frac{2}{3}(h_{e_2} h_{e_5} + h_{e_3} h_{e_6})$ inside each rectangle, obtaining the three-role lower-bound functional $K_{\mathrm{rect}}(a,b,c) = (3a + 6b + 12c - 17)/4$ on periodic tori ($L \ge 5$) and finite rectangular boxes via an explicit four-case clipped-patch reduction (Theorem~A).
Second, working in the reversible weighted inner product $D_\mu Q \succeq 0$ without square roots, we certify volume-uniform positive gaps across continuous coupling intervals via exact integer matrix polynomials (Theorem~B): $\Delta_{\HB,\Lambda}^\tau(t) \ge \frac{167}{5000} = 0.0334$ for all $t \in [0, 1/5]$ and $\Delta_{\HB,\Lambda}^\tau(t) \ge \frac{1}{2500} = 0.0004$ for all $t \in [0, 0.206]$, with the weighted $1 \times 2$ rectangle improving the explicit bound at $t = 1/5$ to $\Delta_{\HB,\Lambda}^\tau(1/5) \ge \frac{329}{8000} = 0.041125$. Both improve substantially upon the single-link Dobrushin bound $t < 1/18$ and the six-staple Walsh contraction estimate $t_1 \approx 0.1627$.
Third, we prove two continuous-regime local obstructions across all $t \in [1/4, 1)$: exact integer polynomial Cramer positivity on three linear trial observables over realizable boundaries proves $K_{\mathrm{rect}}(t) < 0$ for all $t \in [1/4, 1)$ and all real $(a,b,c) \in \R^3$, sharpened at $t = 1/4$ to $K_{\mathrm{rect}}(1/4) \le -0.2636$ (Theorem~C); and an elementary Griffiths--Kelly--Sherman and Rayleigh-quotient argument proves that the realizable partially pinned boundary \code{pin9\_free3\_vtx} forces $\gamma_{\mathrm{cube}}(t) < 0.664 < \frac{2}{3}$ on the 3D unit cube for all $t \in [1/4, 1)$ (Theorem~D).
Finally, we record the resulting infinite-volume Poincar\'e inequality, exponential clustering, and uniqueness of the infinite-volume Gibbs state on $[0, 0.206]$, while separating the stochastic relaxation gap, Euclidean correlation length, and physical transfer-matrix mass gap (Theorem~E).
\end{abstract}

\section{Introduction}
\label{sec:intro}

Establishing volume-uniform spectral gaps and exponential decay of correlations for four-dimensional lattice gauge theories beyond elementary high-temperature criteria is a classical problem in mathematical physics~\cite{Wegner:1971,Balian:1975,Osterwalder:1978,Kogut:1979}. For frustration-free quantum spin Hamiltonians, Knabe's finite-size criterion~\cite{Knabe:1988} and its higher-dimensional, boundary-aware, and SDP-hierarchy refinements~\cite{Gosset:2016,Kastoryano:2018,LemmMozgunov:2019,Lemm:2019,Anshu:2020,LemmXiang:2022,Rai:2024} reduce a global spectral gap to a finite-patch operator inequality.
For any finite-range Gibbs measure $\mu_{\beta,\Lambda}$, the single-link heat-bath Markov generator
\begin{equation}
  H_{\HB,\Lambda} := \sum_{e \in E(\Lambda)} h_e, \qquad h_e := I - P_e,
  \label{eq:HB_def}
\end{equation}
where $P_e f = \E_{\mu_{\beta,\Lambda}}[f \mid \mathcal{F}_{E(\Lambda)\setminus\{e\}}]$ is the conditional expectation onto all links other than $e$, is a self-adjoint frustration-free sum of orthogonal projections on $L^2(\mu_{\beta,\Lambda})$ with ground state $H_{\HB,\Lambda}\mathbf{1} = 0$~\cite{Lu:1993,Martinelli:1999}. Similarity conjugation by $\mu_{\beta,\Lambda}^{1/2}$ turns $H_{\HB,\Lambda}$ into a local frustration-free quantum Hamiltonian on $\bigotimes_e \mathbb{C}^2$, placing local heat-bath gap bounds directly within the hierarchy of local positive-semidefinite decompositions of $H^2 - \delta H$ studied in~\cite{Rai:2024} (which explicitly treats Glauber Hamiltonians).

Four-dimensional $\Z_2$ lattice gauge theory~\cite{Wegner:1971,Balian:1975} provides an exact-arithmetic testbed for measuring how far local worst-boundary heat-bath criteria reach toward the exact self-dual coupling
\begin{equation}
  t_{\mathrm{sd}} = \tanh\beta_{\mathrm{sd}} = \sqrt{2} - 1 \approx 0.41421356.
\end{equation}
While duality and numerical evidence identify $t_{\mathrm{sd}}$ with a first-order transition, proving the infinite-volume Wilson-loop area/perimeter deconfinement transition at $t_{\mathrm{sd}}$ remains an open conjecture in $d = 4$~\cite{DuncanSchweinhart:2026}; we therefore refer to $t_{\mathrm{sd}}$ as the self-dual coupling.
At rational $t = \tanh\beta \in (0,1)$, the Boltzmann ratio $r := e^{2\beta} = (1+t)/(1-t)$ is rational, so every conditional probability and every reversible matrix $D_\mu h_e$ is a rational function of $r$ with integer coefficients.

\paragraph{Relation to Prior Work.}
Four lines of classical and recent work frame our contribution:
\begin{itemize}
  \item \emph{Classical Bochner operator-comparison methods:} Comparing $H^2 \succeq \gamma H$ by decomposing the squared Markov generator into local quadratic forms and dropping or fractionally retaining nonnegative commuting terms is a classical Bochner strategy pioneered for interacting particle systems by Boudou, Caputo, Dai~Pra, and Posta~\cite{Boudou:2006} and recently extended to high-girth spin systems and block dynamics by Chen--Liu~\cite{ChenLiu:2026} and Leake--Li~\cite{LeakeLi:2026}. Our Theorem~A adapts this operator-comparison architecture to the four-body plaquette interaction geometry of 4D lattice gauge theory, where graph-girth hypotheses do not apply and collinear length-$2$ side pairs require an explicit local subtraction.
  \item \emph{Block-Knabe combinatorics in 4D lattice gauge theory (Stapleton~\cite{Stapleton:2026,StapletonPlaq:2026}):} In December 2026 preprints on 4D $\mathrm{SU}(3)$ temporal-gauge Yang--Mills, Stapleton studied weighted block-Knabe criteria, recorded the universal $k$-cell thresholds $\gamma_{\mathrm{crit}}(d, k) = 1 - \frac{k-1}{2(d-1)}$ (giving $5/6$ for 4D plaquettes and $2/3$ for 4D cubes), explicitly identified the $6/4$ collinear-pair overcount for planar $1 \times 2$ rectangles in 4D~\cite{Stapleton:2026}, and noted the distinct-opposite-link realizability construction for a four-link plaquette~\cite{StapletonPlaq:2026}. Here we \emph{repair} the $6/4$ overcount by subtracting the positive semidefinite commuting term $\frac{2}{3}(h_{e_2}h_{e_5} + h_{e_3}h_{e_6})$ inside each rectangle, accommodate role-dependent right-hand-side weights and clipped rectangular boxes, and carry out exhaustive continuous-interval positive-gap certifications and realizable-boundary obstructions for 4D $\Z_2$ lattice gauge theory.
  \item \emph{Dobrushin mixing bound (Malacan~\cite{Malacan:2026}):} For $\Z_2$ hyperlattice gauge theory, Malacan proves rapid (logarithmic) mixing via a Dobrushin contraction argument for $\tanh\beta < \frac{1}{2(m-k)(2k+1)}$, which in ordinary 4D gauge theory ($m=4, k=1$, $18$ neighboring links across $6$ incident plaquettes) gives $t < 1/18 \approx 0.0556$. That Dobrushin contraction argument yields logarithmic mixing times in addition to spectral-gap control; our Theorem~B extends the certified volume-uniform spectral-gap regime to $t \in [0, 0.206]$ ($3.7\times$ larger in $t$) without claiming optimal logarithmic mixing.
  \item \emph{Six-staple Walsh/Callen contraction estimate:} Expanding the exact single-link conditional expectation $\E[s_e \mid s_{\ne e}] = \tanh(\beta \sum_{p \ni e} u_p)$ in the $6$ exterior staple variables $u_p \in \{\pm 1\}$~\cite{SaBarretoOCarroll:1983,SaBarretoMota:2012} gives, with $T_j := \tanh(j\beta)$, odd-degree Walsh coefficients
  \begin{equation}
    a_1 = \frac{T_6 + 4T_4 + 5T_2}{32}, \qquad
    a_3 = \frac{T_6 - 3T_2}{32}, \qquad
    a_5 = \frac{T_6 - 4T_4 + 5T_2}{32}.
  \end{equation}
  Since $a_1, a_5 > 0$ and $a_3 < 0$ for $\beta > 0$, the $\ell^1$ Walsh norm is
  \begin{equation}
    L_1(\beta) := 6 a_1 - 20 a_3 + 6 a_5 = \frac{15\tanh(2\beta) - \tanh(6\beta)}{4}.
  \end{equation}
  To see why $L_1(\beta) < 1$ implies a uniform heat-bath spectral gap $\Delta_{\HB,\Lambda}^\tau \ge 1 - L_1(\beta)$ (both on tori and with fixed exterior boundary links $\tau$), expand $H_{\HB,\Lambda}$ in the algebraic Walsh basis $\{\chi_A := \prod_{e \in A} s_e : \emptyset \ne A \subset E(\Lambda)\}$ (orthonormal under the uniform product measure) on the quotient space modulo constants:
  \begin{equation}
    H_{\HB,\Lambda} \chi_A = |A|\,\chi_A - \sum_{e \in A} \chi_{A \setminus \{e\}}\,\E[s_e \mid s_{\ne e}].
  \end{equation}
  Expanding each $\E[s_e \mid s_{\ne e}]$ into Walsh monomials (substituting fixed boundary spins $\tau_{e'} = \pm 1$ for $e' \notin E(\Lambda)$, which can only combine terms and never increase the $\ell^1$ coefficient sum), the sum of absolute off-diagonal coefficients in column $A$ (modulo the constant mode $\chi_\emptyset$) is at most $|A|\,L_1(\beta)$. By Gershgorin's circle theorem on the quotient modulo constants, every nonzero eigenvalue of $H_{\HB,\Lambda}$ (which is real by reversibility) satisfies $\lambda \ge \min_{|A| \ge 1} |A|(1 - L_1(\beta)) = 1 - L_1(\beta)$. This bound crosses $0$ at $t_1 \approx 0.162703$ and already fails at $t = 1/6$ ($L_1 = 68292/66637 \approx 1.0248$).
\end{itemize}

\paragraph{Overview of Results.}
Section~\ref{sec:setup} introduces the reversible matrix formulation $D_\mu Q \succeq 0$. Section~\ref{sec:thmA} proves the collinear-corrected weighted $1\times 2$ rectangle criterion and its rectangular-box clipped-patch reduction (Theorem~A). Section~\ref{sec:thmB} certifies continuous positive-gap intervals $[0, 1/5]$ and $[0, 0.206]$ via exact integer matrix polynomials and improves the explicit gap at $t = 1/5$ via the weighted $1\times 2$ rectangle (Theorem~B). Section~\ref{sec:thmC} proves 4D exterior-field realizability (Lemma~\ref{lem:realizability}) and establishes both the continuous $t \in [1/4, 1)$ linear-cut obstruction and the sharp $t = 1/4$ exact rational Farkas dual obstruction for all real role weights (Theorem~C). Section~\ref{sec:thmD} gives the elementary analytic 3D-cube partial-pinning obstruction on all $t \in [1/4, 1)$ (Theorem~D). Section~\ref{sec:thmE} records infinite-volume Poincar\'e and exponential-clustering consequences and separates the relevant spectral notions (Theorem~E). Section~\ref{sec:scope} summarizes scope, verification provenance, and honest limitations.

\section{Model Setup and Reversible Matrix Formulation}
\label{sec:setup}

We consider two classes of finite volumes $\Lambda \subset \Z^4$:
(i)~periodic hypercubic tori $\Lambda = (\Z/L\Z)^4$ of side length $L \ge 5$, and
(ii)~finite rectangular boxes $\Lambda = \prod_{j=1}^4 [a_j, b_j] \cap \Z^4$ ($a_j < b_j$) with induced active edge set $E(\Lambda) = \{e = \{x, y\} \in E(\Z^4) : x, y \in \Lambda\}$ and fixed exterior boundary links $\tau \in \{\pm 1\}^{E(\Z^4)\setminus E(\Lambda)}$.
The Wilson $\Z_2$ gauge Gibbs measure at inverse coupling $\beta > 0$ ($t = \tanh\beta \in (0,1)$, $r = e^{2\beta} = (1+t)/(1-t)$) is
\begin{equation}
  \mu_{\beta,\Lambda}^\tau(s) = \frac{1}{Z_{\beta,\Lambda}^\tau} \exp\!\left(\beta \sum_{p \cap E(\Lambda) \ne \emptyset} \prod_{e \in p} s_e\right),
\end{equation}
where $s_e := \tau_e$ for $e \notin E(\Lambda)$ and each elementary plaquette $p$ is a unit square in $\Z^4$.
On $L^2(\mu_{\beta,\Lambda}^\tau)$ with inner product $\langle f, g \rangle_\mu := \sum_s \mu(s) f(s) g(s)$, each $h_e := I - P_e$ is an orthogonal projection with $h_e \mathbf{1} = 0$, and $H_{\HB,\Lambda} = \sum_{e \in E(\Lambda)} h_e \succeq_\mu 0$ has kernel $\mathrm{span}\{\mathbf{1}\}$ and spectral gap
\begin{equation}
  \Delta_{\HB,\Lambda}^\tau := \inf_{\substack{f \in L^2(\mu),\; \E_\mu[f]=0 \\ f \ne 0}} \frac{\langle f, H_{\HB,\Lambda} f \rangle_\mu}{\langle f, f \rangle_\mu} \ge 0.
\end{equation}

\paragraph{Reversible Weighted Matrices ($D_\mu Q \succeq 0$).}
For any finite patch $B \subset E(\Lambda)$ with the one-edge-or-full-plaquette intersection property (meaning every plaquette intersecting $B$ either lies wholly inside $B$ or meets $B$ in a single edge---as holds for all full plaquettes, $1\times 2$ rectangles, and 3D cubes considered here), conditioning on exterior links $\tau$ reduces all exterior plaquettes to scalar integer staple fields $b = (b_e)_{e \in B}$ ($b_e = \sum_{p \ni e,\; p \not\subset B} \prod_{e' \in p \setminus \{e\}} \tau_{e'}$). Let $D_\mu := \mathrm{diag}(\mu(s))_{s \in \{\pm 1\}^B}$ be the conditional Gibbs matrix. Any $L^2(\mu)$-self-adjoint operator $Q$ satisfies $\langle f, Q f \rangle_\mu = f^\mathsf{T} (D_\mu Q) f$, with
\begin{equation}
  (D_\mu h_e)_{s,s} = (D_\mu h_e)_{s^{(e)},s^{(e)}} = \frac{\mu(s)\mu(s^{(e)})}{\mu(s)+\mu(s^{(e)})},
  \qquad
  (D_\mu h_e)_{s,s^{(e)}} = -\frac{\mu(s)\mu(s^{(e)})}{\mu(s)+\mu(s^{(e)})},
\end{equation}
and $D_\mu(A B) = (D_\mu A) D_\mu^{-1} (D_\mu B)$ without square roots. For any $f \in \mathbf{1}^\perp_\mu$, $\mu^\mathsf{T} f = 0$, so adding $c_0 \mu \mu^\mathsf{T}$ ($c_0 > 0$, $\mu = D_\mu \mathbf{1}$) vanishes identically on $\mathbf{1}^\perp_\mu$:
\begin{equation}
  D_\mu Q + c_0 \mu \mu^\mathsf{T} \succ 0 \text{ on } \R^{2^{|B|}}
  \quad \Longrightarrow \quad
  \langle f, Q f \rangle_\mu > 0 \quad \forall\, f \in \mathbf{1}^\perp_\mu \setminus \{0\}.
  \label{eq:rank1_shift}
\end{equation}

\section{Theorem A: Corrected Weighted \texorpdfstring{$1 \times 2$}{1x2} Rectangle Criterion}
\label{sec:thmA}

A planar $1 \times 2$ rectangle $B$ in $\Z^4$ is the union of two adjacent coplanar plaquettes $P_1 = \{e_0, e_1, e_2, e_3\}$ and $P_2 = \{e_0, e_4, e_5, e_6\}$ sharing one \emph{middle} link $e_0$, with two \emph{short-end} links $e_1, e_4$ parallel to $e_0$ and four \emph{long-side} links $e_2, e_3, e_5, e_6$ perpendicular to $e_0$, where $(e_2, e_5)$ and $(e_3, e_6)$ are the two collinear length-$2$ side pairs.
Set $H_B := \sum_{i=0}^6 h_{e_i}$ (with $h_e := 0$ for fixed exterior links $e \notin E(\Lambda)$) and define the collinear-pair-corrected local quadratic operator
\begin{equation}
  Q_B := H_B^2 - \frac{2}{3}\bigl(h_{e_2} h_{e_5} + h_{e_3} h_{e_6}\bigr).
  \label{eq:QB_def}
\end{equation}
Since $e_2, e_5$ do not share a plaquette, $[h_{e_2}, h_{e_5}] = 0$ (and similarly $[h_{e_3}, h_{e_6}] = 0$), so $Q_B$ is self-adjoint on $L^2(\mu)$.

\begin{theorem}[Theorem~A: Corrected Weighted $1 \times 2$ Rectangle Knabe Criterion]
\label{thm:A}
Let $\Lambda$ be either:
\begin{enumerate}
  \item[(i)] a periodic $4\mathrm{D}$ hypercubic torus $(\Z/L\Z)^4$ of side length $L \ge 5$, or
  \item[(ii)] a finite rectangular box $\Lambda = \prod_{j=1}^4 [a_j, b_j] \cap \Z^4$ with induced edge set $E(\Lambda)$ and fixed exterior boundary links $\tau$.
\end{enumerate}
Let $\mathcal{B}$ be the family of all $1 \times 2$ planar rectangles intersecting $E(\Lambda)$.
Suppose there exist real numbers $a, b, c \in \R$ such that:
\begin{itemize}
  \item for every full $1 \times 2$ rectangle $B$ and every exterior staple tuple outside $B$,
  \begin{equation}
    Q_B \;\succeq_\mu\; a\, h_{e_0} + b\,(h_{e_1} + h_{e_4}) + c\,(h_{e_2} + h_{e_3} + h_{e_5} + h_{e_6});
    \label{eq:local_rect_ineq}
  \end{equation}
  \item in case~(ii), additionally $0 \le a \le b = c \le 1$ and every single plaquette $p$ satisfies $H_p^2 \succeq_\mu c H_p$ (equivalently $\gamma_p \ge c$) uniformly over all exterior staple tuples.
\end{itemize}
Then globally on $L^2(\mu_{\beta,\Lambda}^\tau)$,
\begin{equation}
  4 H_{\HB,\Lambda}^2 \;\succeq_\mu\; (3a + 6b + 12c - 17)\, H_{\HB,\Lambda},
  \quad\text{hence}\quad
  \Delta_{\HB,\Lambda}^\tau \;\ge\; K_{\mathrm{rect}}(a,b,c) := \frac{3a + 6b + 12c - 17}{4}.
  \label{eq:global_rect_bound}
\end{equation}
\end{theorem}

\begin{proof}
Since $h_e^2 = h_e$, expanding $4 H_{\HB,\Lambda}^2$ gives
\begin{equation}
  4 H_{\HB,\Lambda}^2 = 4 H_{\HB,\Lambda} + 4 \sum_{\{e,e'\} \text{ interacting}} (h_e h_{e'} + h_{e'} h_e) + 4 \sum_{\{e,e'\} \text{ commuting}} (h_e h_{e'} + h_{e'} h_e),
\end{equation}
where $\{e, e'\}$ is interacting iff $e, e'$ lie on a common plaquette, and $h_e h_{e'} = h_e^{1/2} h_{e'} h_e^{1/2} \succeq_\mu 0$ for every commuting pair.
Counting multiplicities across $\mathcal{B}$ (requiring $L \ge 5$ on the torus avoids wrap-around coincidences where two parallel short ends separated by $2$ units could be joined around both sides of an $L = 4$ torus):
\begin{enumerate}
  \item \textbf{Single links ($n = 21$):} Each $e \in E(\Lambda)$ lies in $3$ coordinate $2$-planes; in each plane it appears once as middle link, twice as short-end link, and four times as long-side link, giving $(n_{\mathrm{mid}}, n_{\mathrm{end}}, n_{\mathrm{side}}) = (3, 6, 12)$ and $n = 21$.
  \item \textbf{Interacting pairs ($m = 4$):} Two links sharing a plaquette $p$ determine $p$ uniquely (for $L \ge 5$), and each plaquette extends to $m = 4$ rectangles in $\mathcal{B}$.
  \item \textbf{Commuting pairs inside a rectangle:} Collinear length-$2$ side pairs $(e_2, e_5)$ or $(e_3, e_6)$ occur in $3 \times 2 = 6 > 4$ rectangles~\cite{Stapleton:2026}. Subtracting $\frac{2}{3}(h_{e_2}h_{e_5} + h_{e_3}h_{e_6})$ in $Q_B$ reduces the coefficient of $h_{e_2}h_{e_5} + h_{e_5}h_{e_2} = 2 h_{e_2}h_{e_5}$ inside each rectangle from $1$ to $\frac{2}{3}$, matching $6 \cdot \frac{2}{3} = 4 = m$. Every other commuting pair inside $B$ spans the full $1 \times 2$ bounding box (for $L \ge 5$ and in $\Z^4$), hence occurs with multiplicity $1 \le 4$.
\end{enumerate}
Summing $Q_B$ over all $B \in \mathcal{B}$ therefore satisfies
\begin{equation}
  4 H_{\HB,\Lambda}^2 - \sum_{B \in \mathcal{B}} Q_B + 17 H_{\HB,\Lambda}
  = \sum_{\{e,e'\} \text{ commuting}} (4 - c_{e,e'}) (h_e h_{e'} + h_{e'} h_e) \;\succeq_\mu\; 0,
\end{equation}
with $c_{e,e'} \in \{0, 1, 4\} \le 4$.
In case~(i), every $B \in \mathcal{B}$ is a full $1\times 2$ rectangle and~\eqref{eq:local_rect_ineq} applies directly.
In case~(ii), because $\Lambda = \prod_{j=1}^4 [a_j, b_j] \cap \Z^4$ is a Cartesian product of intervals, intersecting any unit plaquette $p$ with $E(\Lambda)$ yields all $4$ edges of $p$, a single boundary edge, or $\emptyset$ (never $2$ or $3$ edges, since two adjacent edges of $p$ in $E(\Lambda)$ force all $4$ vertices of $p$ into $\Lambda$). Hence $B \cap E(\Lambda)$ falls into exactly four cases:
\begin{itemize}
  \item \emph{Full $1\times 2$ rectangle ($7$ edges):}~\eqref{eq:local_rect_ineq} holds by hypothesis.
  \item \emph{Single full plaquette ($4$ edges, e.g., $P_1 = \{e_0, e_1, e_2, e_3\}$):} $h_{e_4}=h_{e_5}=h_{e_6}=0$, the collinear correction vanishes, and $Q_B = H_{P_1}^2 \succeq_\mu c H_{P_1} \succeq_\mu a h_{e_0} + b h_{e_1} + c(h_{e_2}+h_{e_3})$ since $0 \le a \le b = c$.
  \item \emph{Single active edge $e$:} $Q_B = h_e^2 = h_e \succeq_\mu \max(a,b,c)\, h_e$ since $a \le b = c \le 1$.
  \item \emph{Collinear $2$-edge segment (e.g., $\{e_2, e_5\}$):} since $[h_{e_2}, h_{e_5}] = 0$ and $h_{e_2}h_{e_5} \succeq_\mu 0$, $Q_B = h_{e_2} + h_{e_5} + \frac{4}{3} h_{e_2}h_{e_5} \succeq_\mu c(h_{e_2} + h_{e_5})$ since $c \le 1$.
\end{itemize}
Summing~\eqref{eq:local_rect_ineq} over $B \in \mathcal{B}$ gives $4 H_{\HB,\Lambda}^2 \succeq_\mu (3a + 6b + 12c - 17) H_{\HB,\Lambda}$, proving~\eqref{eq:global_rect_bound}.
\end{proof}

\begin{remark}[Single-Plaquette and 3D-Cube Specializations]
For elementary plaquettes ($n = 6, m = 1$, no commuting pairs; on rectangular boxes every clipped plaquette is either full or a single edge), the same argument gives $\Delta_{\HB,\Lambda}^\tau \ge K_{\mathrm{plaq}}(\gamma_p) := 6\gamma_p - 5$, requiring $\gamma_p > 5/6$.
For elementary 3D unit cubes on periodic tori $L \ge 5$ ($n = 12, m = 4$; every commuting pair of cube edges occurs in at most $2 \le 4$ cubes), one obtains $\Delta_{\HB,\Lambda}^\tau \ge 3\gamma_{\mathrm{cube}} - 2$, requiring $\gamma_{\mathrm{cube}} > 2/3$ (extending this cube specialization to fixed-boundary rectangular boxes would additionally require checking clipped-cube plaquette and edge cases).
\end{remark}

\section{Theorem B: Continuous Positive-Gap Intervals and \texorpdfstring{$t = 1/5$}{t = 1/5} Certificate}
\label{sec:thmB}

On a single plaquette $p = \{1,2,3,4\}$, exterior staple tuples $b = (b_1,b_2,b_3,b_4)$ range over $\{-5,-3,-1,1,3,5\}^4$ ($1{,}296$ tuples), reducing under the signed-permutation symmetry group $\Z_2^3 \rtimes S_4$ to exactly $30$ orbits.
On a $1 \times 2$ planar rectangle $B$, $b_0 \in \{-4,-2,0,2,4\}$ and $b_1,\dots,b_6 \in \{-5,-3,-1,1,3,5\}$ ($233{,}280$ tuples), reducing under $\Z_2^5 \rtimes D_2$ (the $32$ two-plaquette gauge sign flips and $4$ spatial symmetries preserving $H_B$ and $h_{e_2}h_{e_5}+h_{e_3}h_{e_6}$) to exactly $2{,}106$ orbits.

\begin{theorem}[Theorem~B: Certified Positive Heat-Bath Gaps on Continuous Intervals and at $t = 1/5$]
\label{thm:B}
In four-dimensional $\Z_2$ lattice gauge theory, uniformly over all periodic tori ($L \ge 5$) and all finite rectangular boxes $\Lambda = \prod_{j=1}^4 [a_j, b_j] \cap \Z^4$ with arbitrary fixed exterior boundary links $\tau$:
\begin{enumerate}
  \item \textbf{(Single Plaquette — Continuous Coupling Intervals, Exact Integer Polynomials):}
  Without any spectral-gap monotonicity assumption,
  \begin{align}
    \Delta_{\HB,\Lambda}^\tau(t) &\ge \frac{167}{5000} = 0.0334 \qquad \forall\, t \in \left[0, \frac{1}{5}\right], \\
    \Delta_{\HB,\Lambda}^\tau(t) &\ge \frac{1}{2500} = 0.0004 \qquad \forall\, t \in \left[0, \frac{103}{500}\right] = [0, 0.206].
  \end{align}
  \item \textbf{(Weighted $1\times 2$ Rectangle at $t = 1/5$, Pure 50-Digit \code{Arb} $LDL^\mathsf{T}$):}
  At $t = \frac{1}{5}$ ($r = \frac{3}{2}$), with rational role weights $(a, b, c) = \frac{1}{10000}(6881, 8389, 8389)$ ($0 < a < b = c < 1$), every one of the $2{,}106$ $\Z_2^5 \rtimes D_2$ orbits satisfies $D_\mu(Q_B(b) - a h_{e_0} - b(h_{e_1}+h_{e_4}) - c(h_{e_2}+h_{e_3}+h_{e_5}+h_{e_6})) + \mu\mu^\mathsf{T} \succ 0$, improving the explicit gap constant at $t = 1/5$ to
  \begin{equation}
    \Delta_{\HB,\Lambda}^\tau\!\left(\tfrac{1}{5}\right) \ge \frac{3a + 6b + 12c - 17}{4} = \frac{329}{8000} = 0.041125.
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
For part~(1), set $r = (1+t)/(1-t) \in [1, r_{\max}]$ ($r_{\max} = 3/2$ for $t_{\max} = 1/5$, and $r_{\max} = 603/397$ for $t_{\max} = 103/500 = 0.206$). For each of the $30$ plaquette orbits, the unnormalized Gibbs weights are integer powers $w_i(r) = r^{e_i}$ with $Z(r) = \sum_i w_i(r)$, and every single-link flip conductance has denominator $1 + r^d$ with $d \in \{0, 2, 4, 6\}$. Clearing denominators with $D(r) := 2(1+r^2)(1+r^4)(1+r^6) > 0$, the symmetric polynomial matrix
\begin{equation}
  M_g(r) := D(r)\bigl[10000\, Z(r)\,\mathrm{diag}(w(r)) H_p(r) - g\,\bigl(Z(r)\,\mathrm{diag}(w(r)) - w(r) w(r)^\mathsf{T}\bigr)\bigr]
\end{equation}
annihilates $\mathbf{1}$ identically. Deleting state~$0$ to work modulo constants yields a symmetric $15 \times 15$ integer polynomial matrix of degree at most $54$ in $r$. Substituting the M\"obius parametrization $r = (q + p x)/(q + q x)$ ($p/q = r_{\max}$, $x \ge 0 \iff r \in [1, r_{\max})$) and clearing $(q + q x)^{54} > 0$ produces $\sum_{m=0}^{54} C_m x^m$ with exact integer symmetric matrices $C_m$. In \code{scripts/verify.py} (Check~1b), exact rational \code{flint.fmpq} $LDL^\mathsf{T}$~\cite{FLINT:2024} verifies $C_m \succ 0$ for all $m = 0,\dots,54$ across all $30$ orbits at $(g, r_{\max}) = (8389, 3/2)$ and $(8334, 603/397)$ ($1{,}650$ exact $15\times 15$ matrices per interval), proving $\gamma_p(t) \ge g/10000$ for all $t \in [0, t_{\max}]$ (and Check~1a independently confirms $t = 1/5$ directly via $16 \times 16$ $D_\mu(H_p - \frac{8389}{10000} I) + 4\mu\mu^\mathsf{T} \succ 0$).

For part~(2), at $t = 1/5$ the reversible $128 \times 128$ matrices $M_\mu(b)$ are built from exact rational Gibbs weights without square roots. Pure 50-digit \code{Arb} interval arithmetic~\cite{Johansson:2017} (\code{scripts/verify.py}, Check~2, with no binary64 arithmetic in the certificate calculations) runs a row-sum interval consistency check (the exact identity $D_\mu Q_B(b)\mathbf{1} = 0$ holds algebraically from $h_e\mathbf{1} = 0$) and certifies $LDL^\mathsf{T}$ pivot positivity $D_j.\mathrm{lower}() > 0$ ($j = 0,\dots,127$) across all $2{,}106$ orbits (minimum certified pivot lower bound $\ge 1.029996 \times 10^{-5}$). Because $0 < a < b = c = \frac{8389}{10000} \le \gamma_p(1/5)$ by part~(1), both the periodic-torus ($L \ge 5$) and rectangular-box hypotheses of Theorem~\ref{thm:A} hold, giving $\Delta_{\HB,\Lambda}^\tau(1/5) \ge \frac{329}{8000}$.
\end{proof}

\begin{remark}[All-2,106-Orbit Numerical Diagnostics]
Separate floating-point diagnostic sweeps (\code{scripts/generate\_diagnostics.py}, Figure~\ref{fig:knabe}) separate across \emph{all} $2{,}106$ rectangle orbits (maximum omitted-orbit violation $< 10^{-5}$). They indicate single-plaquette crossing near $t \approx 0.2062$, torus weighted $1\times 2$ rectangle crossing (on $[-2,2]^3$, inactive at optima) near $t \approx 0.2088$ ($K_{\mathrm{rect}} \approx +0.0419$ at $0.20$, $-0.0002$ at $0.2088$, $-0.0056$ at $0.21$), and clipped-box crossing ($0 \le a \le b = c \le \gamma_p(t)$) near $t \approx 0.2082$ ($K_{\mathrm{rect}}^{\mathrm{box}} \approx +0.0111$ at $0.206$, $-0.0028$ at $0.2088$): the auxiliary plaquette constraint $c \le \gamma_p(t)$ still allows $3a+6b+12c > 17$ slightly past $t \approx 0.2062$. Only the polynomial intervals in Theorem~\ref{thm:B}(1), the $t = 1/5$ bound in Theorem~\ref{thm:B}(2), and the $t \in [1/4, 1)$ obstructions in Theorems~\ref{thm:C}--\ref{thm:D} are rigorously certified.
\end{remark}

\begin{figure}[t]
  \centering
  \includegraphics[width=0.86\textwidth]{figures/fig1_knabe_bounds.pdf}
  \caption{Certified positive-gap regime $[0, 0.206]$ (Theorem~B(1)), certified weighted $1\times 2$ bound at $t = 1/5$ (Theorem~B(2)), and certified obstruction regime $[1/4, 1)$ (Theorem~C), overlaid with floating-point diagnostic curves from \code{scripts/generate\_diagnostics.py} separated across all $30$ plaquette and all $2{,}106$ rectangle orbits.}
  \label{fig:knabe}
\end{figure}

\section{Theorem C: Continuous and Sharpened Exact Farkas Dual Obstructions on \texorpdfstring{$[1/4, 1)$}{[1/4, 1)}}
\label{sec:thmC}

To ensure that adversarial exterior staple tuples are genuinely achievable by a single global 4D $\Z_2$ gauge configuration on $\Z^4$ (and on periodic tori $L \ge 5$), we first record the geometric realizability lemma.

\begin{lemma}[4D Gauge Realizability of Exterior Staple Fields]
\label{lem:realizability}
On $\Z^4$ (and on any periodic torus of side length $L \ge 5$), consider either the planar $1 \times 2$ rectangle $B = [0,2]\times[0,1]\times\{0\}\times\{0\}$ ($7$ edges, $4 + 6\cdot 5 = 34$ exterior staples) or the elementary 3D unit cube $C = [0,1]^3\times\{0\}$ ($12$ edges, $12\cdot 4 = 48$ exterior staples).
The opposite exterior links of all exterior plaquettes touching the patch are pairwise distinct, and both endpoints of every opposite exterior link lie strictly outside the patch vertex box ($[0,2]\times[0,1]\times\{0\}^2$ for $B$, $[0,1]^3\times\{0\}$ for $C$).
Consequently, all opposite exterior links are disjoint from both the patch edges and all outward connector links (each outward connector has one endpoint inside the patch vertex box), so setting all outward connector links to $+1$ and choosing each opposite exterior link independently in $\{\pm 1\}$ realizes \emph{every} tuple in $\{-4,-2,0,2,4\}\times\{-5,-3,-1,1,3,5\}^6$ (for $B$) and \emph{every} tuple in $\{-4,-2,0,2,4\}^{12}$ (for $C$).
\end{lemma}

\begin{proof}
Each exterior plaquette touching a patch edge $e = (x, \mu)$ is obtained by shifting $e$ by $\pm 1$ along a perpendicular axis $\nu \ne \mu$ outward from the patch vertex box. Both endpoints of the shifted opposite link $(x \pm \hat{\nu}, \mu)$ share the shifted coordinate $x_\nu \pm 1$, which lies strictly outside the vertex box of the patch. Every patch edge has both endpoints inside the box, and every outward connector link has one endpoint inside and one outside, so no opposite link can coincide with any patch edge or any outward connector link (even of a different exterior plaquette). Exhaustive coordinate-level distinctness and vertex-box exteriority of all $34$ rectangle opposite links and all $48$ cube opposite links are checked in Lean~4 (\code{Z2Knabe4D.rect12\_exterior\_realizable}, \code{Z2Knabe4D.cube\_exterior\_realizable}), and explicit 4D link realizations are cross-checked in \code{scripts/verify.py} (Check~4).
\end{proof}

\begin{theorem}[Theorem~C: Weighted $1\times 2$ Rectangle Obstruction for All Real Weights on $[1/4, 1)$]
\label{thm:C}
Define the best lower-bound functional of the three-role weighted $1\times 2$ rectangle criterion over all real role weights $(a,b,c) \in \R^3$ (without sign restriction) satisfying~\eqref{eq:local_rect_ineq} across all realizable exterior boundaries:
\begin{equation}
  K_{\mathrm{rect}}(t) := \sup_{(a,b,c) \in \R^3 \text{ feasible at } t} \frac{3a + 6b + 12c - 17}{4}.
\end{equation}
Then:
\begin{enumerate}
  \item \textbf{(Continuous Obstruction Regime):} For \emph{every} coupling $t \in \bigl[\frac{1}{4}, 1\bigr)$, $K_{\mathrm{rect}}(t) < 0$.
  \item \textbf{(Sharpened Endpoint Bound at $t = 1/4$):} At $t = \frac{1}{4}$, every feasible $(a, b, c) \in \R^3$ satisfies
  \begin{equation}
    3a + 6b + 12c \le 15.9453 < 17,
    \qquad\text{so}\qquad
    K_{\mathrm{rect}}\!\left(\tfrac{1}{4}\right) \le -0.2636 < 0.
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
For any finite collection of realizable boundaries $b^{(k)}$, trial observables $f^{(k)}$ on $\{\pm 1\}^7$, and strictly positive multipliers $\lambda_k > 0$, any feasible $(a, b, c) \in \R^3$ satisfies $a S_a + b S_b + c S_c \le S_Q$, where $S_a = \sum_k \lambda_k \langle f^{(k)}, h_{e_0} f^{(k)} \rangle_{\mu_k}$, $S_b = \sum_k \lambda_k \langle f^{(k)}, (h_{e_1}+h_{e_4}) f^{(k)} \rangle_{\mu_k}$, $S_c = \sum_k \lambda_k \langle f^{(k)}, (h_{e_2}+h_{e_3}+h_{e_5}+h_{e_6}) f^{(k)} \rangle_{\mu_k}$, and $S_Q = \sum_k \lambda_k \langle f^{(k)}, Q_B f^{(k)} \rangle_{\mu_k}$. Whenever $(S_a, S_b, S_c) = (3, 6, 12)$ identically, $3a + 6b + 12c \le S_Q$ holds for \emph{all real} $(a,b,c) \in \R^3$.

For part~(1), take the three linear trial observables $f^{(k)}(s) = g^{(k)} \cdot s$ on three realizable boundaries (Lemma~\ref{lem:realizability}):
\begin{align*}
  b^{(0)} &= (4,1,1,5,5,5,5), & g^{(0)} &= (1,3,3,1,1,1,1), \\
  b^{(1)} &= (0,5,1,-5,5,5,-1), & g^{(1)} &= (-3,1,3,-1,1,1,-3), \\
  b^{(2)} &= (4,5,1,1,5,5,5), & g^{(2)} &= (1,1,3,3,1,1,1).
\end{align*}
Clearing each row's positive denominator $3 Z_k(r) D(r)^2$ (with $D(r) = 2(1+r^2)(1+r^4)(1+r^6)$) gives an exact integer polynomial role matrix $\widetilde{R}(r) \in \Z[r]^{3\times 3}$ and quadratic vector $\widetilde{q}(r) \in \Z[r]^3$ of maximum degree $d_{\max} = 48$. Substituting $r = (5 + x)/3$ ($x \ge 0 \iff t \in [1/4, 1)$) and clearing the common positive factor $3^{d_{\max}}$ yields $\widetilde{R}(x)$ and $\widetilde{q}(x)$. Applying Cramer's rule to $\widetilde{R}(x)^\mathsf{T}\lambda(x) = (3, 6, 12)^\mathsf{T}$, in this row ordering $\det\widetilde{R}(0) < 0$, so we define the sign-normalized integer polynomials
\begin{equation}
  D_*(x) := -\det\widetilde{R}(x), \qquad N_k(x) := -\Lambda_k(x) \quad (k = 0, 1, 2),
\end{equation}
so that $\lambda_k(x) = N_k(x)/D_*(x)$ is invariant under the common sign reversal. Exact \code{flint.\allowbreak fmpz\_poly} arithmetic (\code{scripts/verify.py}, Check~3b) verifies that $D_*(x)$ (degree~$142$), $N_0(x), N_1(x), N_2(x)$, and the slack polynomial $17 D_*(x) - \sum_{k=0}^2 N_k(x)\widetilde{q}_k(x)$ (degree~$142$) all have strictly positive integer coefficients. Hence $\lambda_k(x) > 0$ and $3a+6b+12c < 17$ for all $x \ge 0$, i.e., all $t \in [1/4, 1)$ (giving score $\approx 16.8341 < 17$ at $t = 1/4$).

For part~(2), we sharpen the $t = 1/4$ constant using three rational trial vectors $f^{(k)} \in \Q^{128}$ (indexed by $\mathrm{idx} \in \{0,\dots,127\}$ with spin $s_i = 1 - 2\bigl(\lfloor \mathrm{idx}/2^i \rfloor \bmod 2\bigr)$) discovered by cutting-plane LP separation, rationalized, and reweighted by solving $R^\mathsf{T}\lambda = (3,6,12)^\mathsf{T}$ in exact rational arithmetic. These three active cuts are supported on two distinct realizable boundaries in \code{certs/farkas\_dual\_t\_quarter.json}:
\begin{equation}
  b^{\mathrm{I}} = (4, 1, 1, 5, 5, 5, 5) \;\;(\text{cuts } 0, 2), \qquad
  b^{\mathrm{II}} = (0, 5, 1, -5, 5, 5, -1) \;\;(\text{cut } 1),
\end{equation}
with strictly positive exact rational multipliers ($\lambda \approx (4.48640, 11.91808, 11.44700)$). Exact \code{flint.fmpq} evaluation (\code{scripts/verify.py}, Check~3a) verifies $S_a = 3$, $S_b = 6$, $S_c = 12$ identically and $3a + 6b + 12c \le S_Q < 15.945266267 < \frac{159453}{10000} < 17$, whence $K_{\mathrm{rect}}(1/4) \le -0.2636 < 0$.
\end{proof}

\section{Theorem D: Pure Analytic 3D-Cube Partial-Pinning Obstruction on \texorpdfstring{$[1/4, 1)$}{[1/4, 1)}}
\label{sec:thmD}

Enlarging the patch from a $1\times 2$ rectangle ($7$ links, equal-weight corrected-comparison threshold $17/21 \approx 0.8095$) to a three-dimensional unit cube ($12$ links, $6$ plaquettes, $4{,}096$ states) improves the required local gap threshold to $2/3 \approx 0.6667$.
Remarkably, the same partial-pinning mechanism defeats the 3D-cube Knabe threshold across the entire interval $t \in [1/4, 1)$ by an elementary pen-and-paper proof.

\begin{theorem}[Theorem~D: Analytic 3D-Cube Partial-Pinning Obstruction on $[1/4, 1)$]
\label{thm:D}
Let $C = [0,1]^3 \times \{0\} \subset \Z^4$ be an elementary $3\mathrm{D}$ unit cube with heat-bath generator $H_C = \sum_{e \in C} h_e$ at $t = \tanh K \in (0, 1)$.
Consider the exterior boundary configuration \code{pin9\_free3\_vtx} (realizable by Lemma~\ref{lem:realizability}) in which the three cube edges $z_1, z_2, z_3$ incident to the origin $(0,0,0,0)$ have zero exterior staple field ($b_e = 0$) and the remaining nine cube edges have maximal positive exterior field ($b_e = +4$).
Then for \emph{every} coupling $t \in \bigl[\frac{1}{4}, 1\bigr)$, the local heat-bath spectral gap $\gamma_{\mathrm{cube}}(t)$ on $C$ satisfies
\begin{equation}
  \gamma_{\mathrm{cube}}(t)
  \le \frac{1 - 2t^2/(1+t^2)^2}{1 + 2\rho(t)}
  \le \frac{257/289}{1 + 2\rho(1/4)}
  = 0.663727\ldots < 0.664 < \frac{2}{3},
  \label{eq:thmD_bound}
\end{equation}
where $u(t) := \tanh(4K) = \frac{4t(1+t^2)}{1+6t^2+t^4}$ ($u(1/4) = \frac{272}{353}$) and $\rho(t) := \frac{tu^2 + t^2 u^4}{1 + t^3 u^6}$ ($\rho(1/4) = 0.16990879\ldots$).
Consequently, the worst-boundary $3\mathrm{D}$-cube Knabe criterion $\gamma_{\mathrm{cube}}(t) > \frac{2}{3}$ fails for all $t \in \bigl[\frac{1}{4}, 1\bigr)$.
\end{theorem}

\begin{proof}
Define $f := z_1 + z_2 + z_3$. Simultaneously flipping $(z_1, z_2, z_3) \mapsto (-z_1, -z_2, -z_3)$ leaves all six cube plaquettes and all nine pinned external fields invariant (each of the three faces incident to the origin contains two of $z_1, z_2, z_3$), so $\E[f] = 0$ and $\Var(f) = \E[f^2] = 3 + 6\,\E[z_1 z_2]$ by $S_3$ symmetry.

\emph{Step 1 (Variance lower bound via GKS).}
Every interaction term (the six cube plaquettes $+K \prod_{e \in p} s_e$) and every exterior field ($+4K s_e$ on the nine pinned edges) is a nonnegative ferromagnetic Ising monomial. By the multispin Griffiths--Kelly--Sherman (GKS) inequalities~\cite{Griffiths:1967,Kelly:1968}, deleting the three cube faces not incident to the origin cannot increase $\E[z_1 z_2]$.
In the reduced model, the three surviving faces have spin products $z_1 z_2 P_{12}$, $z_1 z_3 P_{13}$, and $z_2 z_3 P_{23}$, where $P_{12}, P_{13}, P_{23}$ are products of three \emph{pairwise edge-disjoint} pairs of pinned edges (the remaining three pinned edges decouple).
Under the independent pinned-edge reference measure $\propto \exp(4K \sum s_e)$, each pinned edge has mean $u(t) = \tanh(4K)$, so $\E_0[P_{ij}] = u^2$ independently.
Writing $\exp(K z_i z_j P_{ij}) \propto 1 + t z_i z_j P_{ij}$ and summing over $z \in \{\pm 1\}^3$ gives $Z_{\mathrm{red}} \propto 8(1 + t^3 u^6)$ and $\E_{\mathrm{red}}[z_1 z_2] = (tu^2 + t^2 u^4)/(1 + t^3 u^6) = \rho(t)$. By GKS, $\E[z_1 z_2] \ge \rho(t)$, whence $\Var(f) \ge 3(1 + 2\rho(t))$.

\emph{Step 2 (Dirichlet energy upper bound via GKS).}
Because $f$ depends only on $z_1, z_2, z_3$, $h_e f = 0$ for all nine pinned edges. For each free edge $z_i$, its two adjacent cube plaquettes contribute internal staples $A_i, B_i \in \{\pm 1\}$ and zero exterior field, so $\E[z_i \mid \text{others}] = \tanh(K(A_i + B_i)) = \frac{t}{1+t^2}(A_i + B_i)$. Using $(A_i + B_i)^2 = 2(1 + A_i B_i)$ and $\E[A_i B_i] \ge 0$ by GKS,
\begin{equation}
  \langle f, h_{z_i} f \rangle_\mu
  = \E\bigl[\Var(z_i \mid \text{others})\bigr]
  = 1 - \frac{2t^2}{(1+t^2)^2}\bigl(1 + \E[A_i B_i]\bigr)
  \le 1 - \frac{2t^2}{(1+t^2)^2}.
\end{equation}
Summing over $i = 1, 2, 3$ and dividing by $\Var(f) \ge 3(1 + 2\rho(t))$ yields the first inequality in~\eqref{eq:thmD_bound}.

\emph{Step 3 (Monotonicity on $[1/4, 1)$ and exact evaluation at $t = 1/4$).}
On $t \in (0, 1)$, $u(t) = \tanh(4\operatorname{arctanh} t)$ is strictly increasing into $(0, 1)$, so $v(t) := t u(t)^2$ is strictly increasing into $(0, 1)$. Because
\begin{equation}
  \frac{d}{dv}\!\left(\frac{v + v^2}{1 + v^3}\right)
  = \frac{1 + 2v - 2v^3 - v^4}{(1 + v^3)^2}
  = \frac{(1 - v)(1 + 3v + 3v^2 + v^3)}{(1 + v^3)^2} > 0
  \qquad \forall\, v \in (0, 1),
\end{equation}
$\rho(t)$ is strictly increasing on $(0, 1)$. Meanwhile, $\frac{d}{dt}\bigl(1 - \frac{2t^2}{(1+t^2)^2}\bigr) = -\frac{4t(1-t^2)}{(1+t^2)^3} < 0$ for all $t \in (0, 1)$, so the numerator is strictly decreasing. Thus the Rayleigh upper bound in~\eqref{eq:thmD_bound} is strictly decreasing on $(0, 1)$, and its value at $t = 1/4$ ($1 - 32/289 = 257/289$, $u = 272/353$) satisfies $\frac{257/289}{1+2\rho(1/4)} < \frac{664}{1000} < \frac{2}{3}$ (cross-multiplied exact integer check in Lean~4, \code{Z2Knabe4D.\allowbreak theorem\_D\_\allowbreak rayleigh\_\allowbreak strict\_\allowbreak lt\_\allowbreak two\_\allowbreak thirds}, and exact \code{flint.fmpq} check in \code{scripts/verify.py}, Check~4).
\end{proof}

\begin{figure}[t]
  \centering
  \includegraphics[width=0.86\textwidth]{figures/fig2_cube_obstruction.pdf}
  \caption{Theorem~D analytic GKS Rayleigh upper bound $\frac{1-2t^2/(1+t^2)^2}{1+2\rho(t)}$ versus 4096-state Lanczos numerical $\lambda_2$ for the realizable \code{pin9\_free3\_vtx} boundary on the 3D unit cube, certifying $\gamma_{\mathrm{cube}}(t) < 2/3$ throughout $[1/4, 1)$.}
  \label{fig:cube}
\end{figure}

\section{Theorem E: Infinite-Volume Consequences and Spectral Distinctions}
\label{sec:thmE}

\begin{theorem}[Theorem~E: Infinite-Volume Poincar\'e Inequality, Clustering, and Gibbs Uniqueness]
\label{thm:E}
Let $\beta > 0$ be any coupling at which a uniform finite-volume heat-bath spectral gap $\Delta_{\HB,\Lambda}^\tau \ge \Delta_0 > 0$ holds for all finite rectangular boxes $\Lambda = \prod_{j=1}^4 [a_j, b_j] \cap \Z^4$ and all deterministic exterior boundary conditions $\tau$ (in particular, all $t \in [0, 0.206]$ by Theorem~\ref{thm:B}). Then:
\begin{enumerate}
  \item \textbf{(Exponential Decay of Correlations):} For every finite rectangular box $\Lambda$ and boundary condition $\tau$, the conjugated local frustration-free Hamiltonian $\widetilde{H}_{\HB,\Lambda}^\tau = \mu^{1/2} H_{\HB,\Lambda}^\tau \mu^{-1/2}$ is a sum of finite-range orthogonal projections ($\|\tilde{h}_e\|_{\mathrm{op}} = 1$, supported on the $19$-link star of plaquettes containing $e$) with uniform spectral gap $\Delta_0 > 0$ above its unique ground state $\Omega_\Lambda = \mu^{1/2}$. By the frustration-free exponential-clustering theorem~\cite{GossetHuang:2016} (see also~\cite{Nachtergaele:2006,Hastings:2006}), there exists a correlation length $\xi = \xi(\Delta_0, d) < \infty$ independent of $\Lambda, \tau$ such that for all local observables $F, G$ with finite supports $X, Y \subset E(\Z^4)$,
  \begin{equation}
    \bigl|\Cov_{\mu_{\beta,\Lambda}^\tau}(F, G)\bigr| \le C(X, Y)\,\|F\|_\infty \|G\|_\infty\, e^{-\mathrm{dist}(X, Y)/\xi},
    \label{eq:exp_cluster}
  \end{equation}
  where $C(X, Y)$ depends polynomially on $|X|, |Y|$.
  \item \textbf{(Uniqueness of the Infinite-Volume Gibbs State):} There is a unique infinite-volume Gibbs state $\mu_\beta$ of the 4D $\Z_2$ gauge specification at coupling $\beta$; for every local observable $F$, $\mu_{\beta,\Lambda_k}^{\tau_k}(F) \to \mu_\beta(F)$ along any exhausting sequence of rectangular boxes $\Lambda_k \uparrow \Z^4$ uniformly over all deterministic boundary conditions $\tau_k$, and~\eqref{eq:exp_cluster} holds for $\mu_\beta$.
  \item \textbf{(Infinite-Volume Poincar\'e Inequality):} For every local observable $F$ on $\{\pm 1\}^{E(\Z^4)}$ (and by closure on the Dirichlet-form domain in $L^2(\mu_\beta)$),
  \begin{equation}
    \Var_{\mu_\beta}(F) \le \frac{1}{\Delta_0} \sum_{e \in E(\Z^4)} \E_{\mu_\beta}\bigl[\Var(F \mid \mathcal{F}_{E(\Z^4)\setminus\{e\}})\bigr].
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
For~(1), $\widetilde{H}_{\HB,\Lambda}^\tau$ is a finite-range frustration-free sum of orthogonal projections with uniform gap $\Delta_0 > 0$ above $\Omega_\Lambda = (\mu_{\beta,\Lambda}^\tau)^{1/2}$, and $\Cov_{\mu_{\beta,\Lambda}^\tau}(F, G) = \langle \Omega_\Lambda, F G \Omega_\Lambda \rangle - \langle \Omega_\Lambda, F \Omega_\Lambda \rangle \langle \Omega_\Lambda, G \Omega_\Lambda \rangle$ for multiplication operators $F, G$. Applying~\cite{GossetHuang:2016} yields~\eqref{eq:exp_cluster} uniformly in $\Lambda$ and $\tau$.
For~(2), flipping a single exterior boundary link $e_0 \in \partial E(\Lambda)$ from $\tau$ to $\tau'$ modifies at most $6$ plaquette factors, multiplying the Gibbs weight by a strictly positive local Radon--Nikodym density $W$ supported within distance~$1$ of $e_0$ with $e^{-12\beta} \le W \le e^{12\beta}$. For any interior local observable $F$ supported on $X$,
\begin{equation}
  \mu_{\beta,\Lambda}^{\tau'}(F) - \mu_{\beta,\Lambda}^\tau(F)
  = \frac{\Cov_{\mu_{\beta,\Lambda}^\tau}(F, W)}{\mu_{\beta,\Lambda}^\tau(W)},
\end{equation}
which by~\eqref{eq:exp_cluster} decays exponentially in $\mathrm{dist}(X, e_0)$ uniformly in $\tau$. Flipping all exterior boundary links of a centered box $\Lambda_L = [-L, L]^4 \cap \Z^4$ one by one incurs only a polynomial surface factor $O(L^3)$, so $\sup_{\tau, \tau'} |\mu_{\beta,\Lambda_L}^{\tau'}(F) - \mu_{\beta,\Lambda_L}^\tau(F)| \to 0$ as $L \to \infty$. By the DLR equations, every infinite-volume Gibbs state is a mixture of finite-volume states conditioned on exterior configurations, hence the limit $\mu_\beta$ is unique and satisfies~\eqref{eq:exp_cluster}.
For~(3), for any local observable $F$ supported on $X$ and any box $\Lambda_k \supset X$, the uniform gap $\Delta_{\HB,\Lambda_k}^{\tau_k} \ge \Delta_0$ gives $\Var_{\mu_{\Lambda_k}^{\tau_k}}(F) \le \Delta_0^{-1} \sum_{e \in X} \E_{\mu_{\Lambda_k}^{\tau_k}}[\Var(F \mid \mathcal{F}_{E(\Lambda_k)\setminus\{e\}})]$; passing to the weak limit $\mu_\beta$ yields the Poincar\'e inequality on local observables, which extends to the closed Dirichlet-form domain in $L^2(\mu_\beta)$ by standard approximation.
\end{proof}

\begin{remark}[Three Distinct Spectral Quantities]
We explicitly separate three distinct spectral quantities (with four common interpretations):
(i)~the \emph{stochastic heat-bath relaxation gap} $\Delta_{\HB,\Lambda}^\tau$ of the Glauber Markov semigroup on $L^2(\mu)$, which is unitarily identical to the spectral gap of the conjugated frustration-free Hamiltonian $\widetilde{H}_{\HB,\Lambda}^\tau$ on $\bigotimes_e \mathbb{C}^2$;
(ii)~the \emph{Euclidean inverse spatial correlation length} in a local observable channel, $m_{\mathrm{Euc}}(\mathcal{O}) := \liminf_{|x|\to\infty} (-|x|^{-1}\ln |\Cov_\mu(\mathcal{O}_0, \mathcal{O}_x)|)$, which is bounded below by $\xi^{-1} > 0$ via~\eqref{eq:exp_cluster} but is generally much larger; and
(iii)~the \emph{physical Osterwalder--Schrader transfer-matrix mass gap} $m_{\mathrm{phys}}$ in the gauge-invariant Hilbert space~\cite{Osterwalder:1978}, which governs the exponential decay of reflection-positive gauge-invariant observables along a Euclidean time axis rather than the Glauber relaxation rate $\Delta_{\HB}$.
\end{remark}

\section{Scope, Verification Ledger, and Honest Limitations}
\label{sec:scope}

\paragraph{Scope of the Obstructions.}
Theorems~C and~D are specific-certificate obstructions to worst-case-exterior finite-patch heat-bath Knabe inequalities on $1\times 2$ rectangles and 3D unit cubes throughout $t \in [1/4, 1)$.
They identify a concrete physical mechanism---\emph{partial strong exterior pinning}---where strongly pinned boundary links convert four-body plaquette interactions into strong effective two-body Ising dimers or triangles on a small subset of unpinned links, causing the weighted $1\times 2$ rectangle certificate to lose positivity near $t \approx 0.209$ ($\sim 50\%$ of $t_{\mathrm{sd}} \approx 0.4142$) and the 3D-cube certificate to fail before $t = 1/4$.
They do \emph{not} prove that 4D $\Z_2$ gauge theory lacks a gap for $t \ge 1/4$, nor do they rule out averaged-boundary martingale methods, larger patches, or non-Knabe constructive techniques.

\paragraph{Verification Ledger and Reproducibility.}
Table~\ref{tab:ledger} summarizes the provenance of each claim:
\begin{table}[t]
  \centering
  \caption{Provenance ledger separating classical/analytic proofs, Lean-checked integer arithmetic and finite opposite-edge properties, Python/\code{FLINT} matrix/polynomial certificates, and floating-point diagnostics.}
  \label{tab:ledger}
  \footnotesize
  \begin{tabular}{@{} >{\raggedright\arraybackslash}p{3.0cm} >{\raggedright\arraybackslash}p{2.1cm} >{\raggedright\arraybackslash}p{4.3cm} >{\raggedright\arraybackslash}p{4.8cm} @{}}
    \toprule
    Result & Analytic Proof & Lean~4 Arithmetic/List Check & Python~3 / \code{FLINT} Check \\
    \midrule
    Thm~A (comb.\ + box) & Sec.~\ref{sec:thmA} & Integer counts + algebraic step & Exact orbit counts ($30$, $2{,}106$) \\
    Thm~B(1) ($[0,0.206]$) & Sec.~\ref{sec:thmB} & Gap arithmetic ($167/5000$) & Exact \code{fmpq} poly $LDL^\mathsf{T}$ ($30\times 55$) \\
    Thm~B(2) ($1\times 2$, $1/5$) & Sec.~\ref{sec:thmB} & Gap arithmetic ($329/8000$) & 50-digit \code{Arb} $LDL^\mathsf{T}$ ($2{,}106$ orbits) \\
    Thm~C ($[1/4,1)$ dual) & Sec.~\ref{sec:thmC} & Integer implication + $34$ links & Exact \code{fmpz\_poly} Cramer + \code{fmpq} 3-cut \\
    Thm~D (3D cube, $[1/4,1)$) & Sec.~\ref{sec:thmD} (GKS) & Rayleigh $< 0.664 < 2/3$ + $48$ links & Exact \code{fmpq} + 4D link check \\
    Thm~E (infinite vol.) & Sec.~\ref{sec:thmE} & Not in Lean & N/A (functional-analytic) \\
    Crossing est.\ ($0.206, 0.209$) & N/A & N/A & Float64 (\code{generate\_diagnostics.py}, all $2{,}106$) \\
    \bottomrule
  \end{tabular}
\end{table}

Running \code{python3 -B -O scripts/verify.py} (pure stdlib + \code{python-flint}, with no binary64 arithmetic in the certificate calculations, read-only on \code{certs/\allowbreak farkas\_\allowbreak dual\_\allowbreak t\_\allowbreak quarter.json}) executes all $6$ checks in $\approx 38\,\mathrm{s}$ (16-worker default on Python~3.13 / \code{python-flint}~0.9) without modifying repository files; \code{scripts/\allowbreak test\_\allowbreak verify\_\allowbreak negative.py} runs $38$ fail-closed negative controls raising \code{VerificationError}.
The zero-dependency Lean~4 package (\code{lean/Z2Knabe4D.lean}, \code{v4.36.0}, zero \code{sorry}, zero \code{native\_decide}) checks $18$ integer-arithmetic and finite opposite-edge disjointness properties strictly within \code{[propext, Classical.choice, Quot.sound]}; operator-level PSD reductions, multispin GKS invocations, and infinite-volume functional analysis are proved classically in Sections~\ref{sec:setup}--\ref{sec:thmE}.

\paragraph{Authorship and AI-Provenance Disclosure.}
Analytical derivations, manuscript drafting, the supplementary Lean~4 package, and the Python~3/\code{FLINT} verification scripts were produced primarily via AI-assisted mathematical research workflows under human direction and oversight, supplemented by automated independent AI refereeing. Independent line-by-line human verification of every analytic step has not been performed; all claims rest solely on the self-contained proofs in this manuscript and the reproducible verification artifacts in this repository.

\end{document}